\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,microtype}
\usepackage{hyperref}
\hypersetup{pdftitle={Hadamard sections of Paley matrices},pdfauthor={Alexander Kolpakov},
 colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\BH}{\mathrm{BH}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\one}{\mathbf1}
\title{Hadamard sections of Paley matrices}
\author{Alexander Kolpakov}
\date{8 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Over an odd finite field of size \(q\), the matrix of quadratic characters
of differences contains a real Hadamard submatrix of order twelve exactly
when \(q\ge47\) and \(q\ne49\). For prime fields this answers a question of
Nuñez Ponasso and gives a Butson matrix of order \(12p\) over the \(p\)th
roots of unity for every prime \(p\ge47\). The smallest odd field
admitting an order-sixteen section has 127 elements.
Any prescribed real Hadamard matrix of order \(h\ge2\) occurs up to signed
permutations when \(q>(h-1)(2^{h-1}+1)\). We give finite certificates
for the remaining order-twelve cases. A Fourier calculation explains
how each section determines the entries of the larger square. For twelve
fixed columns of independent random signs, the median height needed to
find a Hadamard submatrix lies between 587 and 628 rows. At sixteen
columns it lies between 4,682 and 4,841 rows.
\end{abstract}

\section{A question about twelve rows}

Write down the nonzero squares modulo an odd prime \(p\). In a table with
rows and columns numbered by the field elements, put \(+1\) at \((a,b)\)
when \(a-b\) is on the list, \(-1\) when \(a-b\) is a nonsquare, and zero
when \(a=b\). Can one select twelve rows and twelve columns so that every
two selected rows agree in six places and disagree in the other six?
This question matters because the twenty-four labels determine a much
larger matrix. At \(p=47\), for instance, they specify all \(564^2\)
entries of a square whose rows are mutually orthogonal.

In the notation of Paley’s construction \cite{Paley}, the table is the \emph{Paley core} \(Q_q=(\chi(a-b))_{a,b\in\F_q}\), also
called the Jacobsthal matrix. Here \(q\) can be any odd prime power and
\(\chi\) is its quadratic character, with \(\chi(0)=0\).
A \emph{Hadamard section of order \(h\)} means a choice of \(h\) row labels
and \(h\) column labels for which the submatrix \(S\) has entries \(\pm1\)
and \(SS^{\mathsf T}=hI\). The two sets of labels are necessarily disjoint.
A \(\BH(n,k)\) is an \(n\)-square matrix of \(k\)th roots of unity satisfying
\(HH^*=nI\), where \(H^*\) denotes the conjugate transpose.

\begin{theorem}\label{th:main}
For odd prime powers \(q\), the Paley core \(Q_q\) has a Hadamard section
of order twelve if and only if \(q\ge47\) and \(q\ne49\).
Among odd prime powers, the least \(q\) for which \(Q_q\) has a section of order sixteen is \(127\).
\end{theorem}

Nuñez Ponasso proved existence of \(\BH(12p,p)\) for primes \(p>197\)
and asked which primes up to 197 have the twelve-row section
\cite[Theorem 4.5.9 and Research Problem 11]{NP}. The answer is every
prime from 47 through 197, starting with \(47,53,59,61\). His search also
found order-sixteen sections at much larger primes. Our second assertion
locates the first such section. It leaves open the full set of field sizes for
order sixteen. Both assertions concern a specified field table.
For example, a \(\BH(36,3)\) exists by taking the tensor square of a
\(\BH(6,3)\) \cite{NP}, even though \(Q_3\) has only three rows.

\begin{corollary}\label{cor:bh}
If \(q=p^e\) satisfies the order-twelve condition in
Theorem~\ref{th:main}, there is a \(\BH(12q,p)\).
In particular there is a \(\BH(12p,p)\) at every prime \(p\ge47\).
For example \(q=121,125,343\) gives
\(\BH(1452,11),\BH(1500,5),\BH(4116,7)\), respectively.
There is also a \(\BH(2032,127)\).
\end{corollary}

The passage from a section to a Butson matrix is due to de Launey and
Dawson \cite{DD92,DD94}. Szöllősi explained its relation to Gauss sums and
mutually unbiased bases \cite{Sz}, using a block construction of McNulty
and Weigert \cite{MW}. We give the entry formula and two proofs in
Section~\ref{sec:tensor}. Our contribution is finding or excluding the
sections. An elementary sampling argument makes the large-field part
short enough that we can check the whole remaining interval ourselves.
Appendix~\ref{app:replay} gives the repository and commands for checking
the coordinates and repeating the finite exclusions.

\section{How a section gives a square of roots of unity}\label{sec:tensor}

To choose a section, we specify which block rows and which block columns
to keep. Inside each chosen block we keep every row and every
column. We first carry this out over the field of five elements, where
one can check the whole construction with the list of squares modulo five.

\subsection{Four blocks giving ten orthogonal rows}\label{sec:ten}

Write \(\zeta=\exp(2\pi i/5)\). All exponents in this example are read
modulo five. For a coefficient \(c\), let \(B_c\) be the five-by-five
matrix whose entry in row \(x\) and column \(y\) is
\(\zeta^{c(x-y)^2}\), with \(x,y=0,1,2,3,4\).
The outer table also has five rows and five columns, labeled \(a,b\).
Its cell at \((a,b)\), for \(a\ne b\), holds the entire block
\(B_{(a-b)^{-1}}\). The diagonal cells are unavailable because zero has no
multiplicative inverse.

Choose outer rows \(a=0,1\) and columns \(b=2,3\), in that order. Their
four differences and the inverses of those differences are
\[
 (a-b)=\begin{pmatrix}3&2\\4&3\end{pmatrix},
 \qquad ((a-b)^{-1})=\begin{pmatrix}2&3\\4&2\end{pmatrix}
 \quad\text{in }\F_5.
\]
For example, \(0-2=3\) in this field and \(3\cdot2=1\). Also
\(4\cdot4=1\). Our chosen square is therefore
\[
                 H=\begin{pmatrix}B_2&B_3\\ B_4&B_2\end{pmatrix}.
\]
The first five rows are labeled \((0,x)\), the next five \((1,x)\).
Likewise the first five columns are \((2,y)\), the next five \((3,y)\).
For instance the entry in row \((0,1)\) and column \((3,4)\) is in
\(B_3\) and equals \(\zeta^{3(1-4)^2}=\zeta^2\).

To take the inner product of two rows, multiply each entry of the first
by the conjugate of the corresponding entry of the second. Thus we
\emph{subtract} exponents, then sum the resulting powers of \(\zeta\).
Start with rows \((0,0)\) and \((1,0)\). In the first five positions their
exponents differ by \((2-4)y^2=3y^2\), and in the last five by
\((3-2)y^2=y^2\). Listing the differences in column order gives
\[
\begin{array}{c|ccccc}
 y&0&1&2&3&4\\ \hline
 3y^2&0&3&2&2&3\\
 y^2 &0&1&4&4&1
\end{array}
\]
Each residue occurs twice in the two lines together. The inner product
is \(2(1+\zeta+\zeta^2+\zeta^3+\zeta^4)=0\), by the geometric sum
formula.

\begin{samepage}
There are \(5\cdot5=25\) ways to take one row from each block row.
Why does the same count work for \((0,x)\) and \((1,x')\)?
Put \(\delta=x-x'\) and \(t=y-x'\). As \(y\) runs through the field, so
does \(t\). In the two blocks the exponent differences are
\[
\begin{aligned}
 2(\delta-t)^2-4t^2 &= 3(t+\delta)^2-\delta^2,\\
 3(\delta-t)^2-2t^2 &=   (t+2\delta)^2-\delta^2 .
\end{aligned}
\]
\end{samepage}
Translating \(t\) permutes each line of the table. Both lines then
subtract the \emph{same} residue \(\delta^2\) from every value. This
permutes the names of the five residues in the combined list, so each
still occurs twice.

The other \(2\binom52=20\) pairs lie within a block row. For two distinct
inner rows \(x,x'\) in a block \(B_c\) the difference is
\[
          c(x-y)^2-c(x'-y)^2=c(x-x')(x+x'-2y).
\]
This is linear in \(y\) with nonzero slope, so each residue occurs once
in each block. These 20 pairs and the previous 25 account for every
pair of distinct rows. Each row has ten entries of absolute value one,
giving \(HH^*=10I\).

There is a reason the two lines of the table complement each other.
The quadratic character \(\chi\) takes the value \(+1\) on the nonzero
squares \(1,4\) and \(-1\) on \(2,3\). Applied to the four differences
\(a-b\), it gives the sign matrix
\[
                 S=\begin{pmatrix}-1&-1\\+1&-1\end{pmatrix}.
\]
In the first block column the two signs have product \(-1\), and the
coefficient \(2-4=3\) of the exponent difference is a nonsquare. In the
second their product is \(+1\), and \(3-2=1\) is a square. Multiplication
by 3 sends the nonzero squares \(1,4\) to the two nonsquares \(3,2\).
Thus each block supplies the two nonzero residues missed by the other.
The small row dot product \((-1)(+1)+(-1)(-1)=0\) counts exactly this
balance. We next derive the relation for any two outer rows.

\subsection{Counting differences over an odd finite field}\label{sec:differences}

Let \(q=p^e\) be odd and take disjoint lists of field elements
\(A=(a_1,\ldots,a_h)\) and \(B=(b_1,\ldots,b_h)\). In the small
matrix put \(S_{ij}=\chi(a_i-b_j)\), with \(\chi\) the quadratic
character of \(\F_q\) and \(\chi(0)=0\). In the large matrix take
\begin{equation}\label{eq:lift}
 H_{(i,x),(j,y)}=\psi\!\left(\frac{(x-y)^2}{a_i-b_j}\right),
 \qquad x,y\in\F_q .
\end{equation}
Here \(\psi(t)=\exp(2\pi i\,\tr(t)/p)\) converts field elements to
\(p\)th roots of unity. The trace
\(\tr(t)=t+t^p+\cdots+t^{p^{e-1}}\) is linear over \(\F_p\).
Its polynomial is nonzero and has degree below \(q\), so the trace takes
a nonzero value. Its image is all of \(\F_p\), and each value has
\(q/p\) preimages. For a prime
field the trace is just \(t\). Additivity gives
\(\psi(u)\overline{\psi(v)}=\psi(u-v)\), so we may count differences
in the field before taking their phases.

For two distinct rows with the same outer label the linear calculation
in Section~\ref{sec:ten} still works. For different outer labels put
\(u=a_i-b_j\) and \(v=a_{i'}-b_j\) in block column \(j\). Completing
the square in the exponent difference gives
\[
 \frac{(x-y)^2}{u}-\frac{(x'-y)^2}{v}
  =\alpha_j(y-y_j)^2+d,\qquad
 \alpha_j=\frac{v-u}{uv},\quad
 y_j=\frac{vx-ux'}{v-u},\quad
 d=\frac{(x-x')^2}{u-v}.
\]
The center \(y_j\) can change from one block column to another. The value
\(d\) cannot, because \(u-v=a_i-a_{i'}\). This is the common output shift
\(-\delta^2\) we saw modulo five. For any field element \(z\), the
number of positions yielding \(z\) in this block is
\(1+\chi(z-d)\chi(\alpha_j)\). Indeed \(y-y_j\) can be any square root
of \((z-d)/\alpha_j\), and a field element \(s\) has \(1+\chi(s)\)
square roots. By multiplicativity,
\[
 \chi(\alpha_j)=\chi(a_{i'}-a_i)\chi(a_i-b_j)\chi(a_{i'}-b_j)
               =\chi(a_{i'}-a_i)S_{ij}S_{i'j}.
\]
Summing over \(j\), the total multiplicity of \(z\) is
\[
             h+\chi(z-d)\chi(a_{i'}-a_i)(SS^{\mathsf T})_{ii'}.
\]
If \(S\) is Hadamard the second term vanishes. Every field difference
then occurs exactly \(h\) times for every pair of distinct rows. This
makes the field exponents a generalized Hadamard matrix over the additive
group of \(\F_q\). Each prime-field trace occurs \(hq/p\) times, so the row inner
product is \(hq/p\) times the sum of all \(p\)th roots and hence zero. At order 564,
for instance, every one of the \(158{,}766\) row pairs gives twelve copies
of each residue modulo 47. The corresponding vanishing sum splits into
regular \(p\)-gons. A single such polygon is irreducible because the
minimal polynomial of a primitive \(p\)th root is \(1+X+\cdots+X^{p-1}\).

\subsection{Why a character table occurs}\label{sec:bases}

The difference count explains why the section works. A change of basis
explains how one can arrive at its entry formula. The additive character
table of \(\F_q\) has entries \(\psi(tx)\). The inner product of two
distinct columns is \(\sum_t\psi(ut)\) for some \(u\ne0\).
Multiplication by \(u\) permutes the field. Translating the sum by a
point with nontrivial character multiplies it by a phase different from
one while preserving its value, so it is zero. Taking a tensor product
of a Hadamard section \(S\) with this table gives orthogonal rows.
Its minus signs introduce phases outside the \(p\)th roots. To keep
the smaller alphabet we use a different Fourier basis for each outer
label. Put
\[
             U_a(t,x)=q^{-1/2}\psi(at^2+2xt).
\]
Its columns are normalized Fourier columns, relabeled by \(2x\), with
each row multiplied by \(\psi(at^2)\). They form an orthonormal basis.
For \(b\ne a\), the inner products between the bases at \(a\) and \(b\) are
\[
 (U_a^*U_b)_{x,y}
   =\frac1q\sum_t\psi((b-a)t^2+2(y-x)t)
   =\frac Gq\,\chi(b-a)\,
       \psi\!\left(\frac{(x-y)^2}{a-b}\right),\qquad
       G=\sum_t\psi(t^2).
\]
Indeed, writing \(c=b-a\) and \(u=y-x\), the exponent in the sum is
\(c(t+u/c)^2-u^2/c\). Translation permutes the values of \(t\), leaving
the constant term \(-u^2/c\) in the phase. For \(c\ne0\), counting the solutions of \(t^2=z\)
gives \(\sum_t\psi(ct^2)=\sum_z(1+\chi(z))\psi(cz)=\chi(c)G\).
Finally write \(|G|^2=\sum_{s,t}\psi(s^2-t^2)\) and change variables
by \((u,v)=(s-t,s+t)\). This is a bijection in odd characteristic.
The inner sum \(\sum_v\psi(uv)\) vanishes except when \(u=0\), when
it is \(q\). Thus \(|G|=\sqrt q\) and each cross-basis inner product has magnitude
\(q^{-1/2}\). Bases with this property are called mutually unbiased.

For the general block construction of McNulty and Weigert \cite{MW,Sz},
let \(W=(w_{ij})\) be an \(h\)-square matrix of unit phases, and give
every block row and column a unitary basis \(U_i,V_j\) of dimension
\(q\). Use the blocks \(L_{ij}=\sqrt q\,w_{ij}U_i^*V_j\).
In the \((i,k)\) block of the row Gram, the same \(V_j\) occurs twice.
Therefore
\[
 (LL^*)_{ik}
   =q\sum_j w_{ij}\overline{w_{kj}}\,U_i^*V_jV_j^*U_k
   =q(WW^*)_{ik}\, U_i^*U_k .
\]
This gives \(LL^*=hqI\) exactly when \(WW^*=hI\). Cross-basis
unbiasedness makes the entries flat. In the prime-field example increasing
\(x,y\) together preserves \(x-y\), so each row of a block is a cyclic
shift of the previous one. Such a block is called circulant and can be
specified by its first row. Over an extension field all additive
translations still preserve the entries. The Gram calculation itself
applies to arbitrary bases. The search for outer labels may likewise
use any disjoint sets. Section~\ref{sec:twelve} explains how short
orbits help in finding them.

In our application take \(W=S\), \(U_i=U_{a_i}\) and \(V_j=U_{b_j}\).
The sign \(S_{ij}\) and the sign \(\chi(b_j-a_i)\) in the basis change
multiply to the common sign \(\chi(-1)\). Removing the common factor
gives precisely \eqref{eq:lift}. In matrix form,
\begin{equation}\label{eq:tensor}
 H=\frac{q}{\chi(-1)G}\,
       \operatorname{diag}(U_{a_i}^*)\,(S\otimes I_q)\,
       \operatorname{diag}(U_{b_j}).
\end{equation}
The scalar has absolute value \(\sqrt q\) and the two block diagonal
matrices are unitary. This proves Corollary~\ref{cor:bh} from the
existence of the small sections. Appendix~\ref{app:whole} describes
what the same bases give when we keep all the blocks and allow zeros.

\section{Embedding a prescribed Hadamard matrix}\label{sec:bound}

For large fields it pays to choose the rows as well as the columns.
We use one extra point so that the first row is constant. Write
\(P=\F_q\cup\{\infty\}\) for the projective line. Represent a finite
point \(x\) by \(v_x=(x,1)\) and infinity by \(v_\infty=(1,0)\).
The projective sign table has entry \(\chi(\det(v_a,v_b))\). Its finite
part is \(Q_q\), and the infinity row is \(+1\) on all finite columns.

An invertible two-by-two matrix acts on \(P\). Applying it to both
arguments multiplies each determinant by a common factor, and returning
the two vectors to the chosen representatives introduces one factor for
each point. In the character table these become just row and column signs.
In particular, when the chosen row and column sets leave a point unused,
we may send that point to infinity and obtain a signed-equivalent affine
section. Signed equivalence allows independent row and column signs and
permutations. It preserves the Hadamard identity.

\begin{theorem}\label{th:embedding}
Let \(W\) be a real Hadamard matrix of order \(h\ge2\). For every odd
prime power
\[
                     q>(h-1)(2^{h-1}+1)
\]
there is a submatrix of \(Q_q\) signed-equivalent to \(W\).
\end{theorem}

\begin{proof}
Change column signs so that the first row of \(W\) is positive. Use the
infinity row for it. For each of the remaining \(s=h-1\) rows, independently
choose a uniform field point \(a\) and a uniform sign \(\epsilon\). Its entry
at a finite column \(b\) is \(\epsilon\chi(a-b)\). Initially repetitions
of \(a\) are allowed.

Fix the last \(s\) signs of one target column. Let \(N\) be the number
of finite columns agreeing with all of them. For each trial row and each
column the probability of the requested sign is \(u=(q-1)/(2q)\).
Thus \(\mu=\E N=qu^s\). For distinct columns \(b,c\), both must receive
the same requested sign in a given trial row. The character identity
\[
                 \sum_a\chi((a-b)(a-c))=-1
\]
follows by substituting \(t=(a-b)/(a-c)\) for \(a\ne c\). These \(t\)
run through all values except 1, and the missing squared factor
\((a-c)^2\) has character 1. Of the \(q-2\) positions outside \(b,c\)
exactly \((q-3)/2\) give equal signs. Half of the independent sign
choices give the requested orientation. The joint probability in one
row is therefore \(v=(q-3)/(4q)<u^2\).

The indicators for the two columns have joint expectation \(v^s\).
Their covariance is negative, so \(\operatorname{Var}N\le\mu\).
By Cauchy--Schwarz,
\(\Prob(N>0)\ge(\E N)^2/\E N^2\ge\mu/(1+\mu)\).
Bernoulli's inequality gives
\(\mu=q2^{-s}(1-1/q)^s\ge(q-s)/2^s>h-1\).
A union bound over the \(h\) target columns now gives probability at most
\(h/(1+\mu)<1\) that any target is missing.

The target columns have different sign patterns, so we can take a distinct
point for each of them. After fixing the oriented rows, collect all
field points with the first
target signature in one set, all those with the second in another, and
so on. Once each set is nonempty, every choice of one point from each
set gives the same small sign matrix. The chosen points still determine
the exponents in the larger matrix through \eqref{eq:lift}.
A chosen column cannot coincide with a chosen row,
since their intersection would be zero. Two trial rows at the same field
point would be proportional on these columns, whereas the target rows are
orthogonal. Thus the rows, too, are distinct. The numerical hypothesis
gives \(q+1>2h\). Send an unused point to infinity to finish.
\end{proof}

Theorem~\ref{th:embedding} gives an elementary sufficient bound of order
\(h2^h\) when the row labels are free. For comparison, the explicit
sufficient bound in de Launey and Dawson's asymptotic construction is
\(q>((h-2)2^{h-2})^2\) \cite{DD94,NP}. General results on prescribed
sign patterns in large Hadamard matrices go back at least to Frankl,
Rödl and Wilson \cite{FRW}. Here the explicit bound makes a complete
finite check practical. At \(h=12\) it leaves only \(q\le22{,}539\).

The proof even specifies how to choose the rows deterministically.
For target column \(j\) let \(N_j\) count its final matches and take
\(L=1+\mu\). If a target is missing, \(\Phi=\sum_j(1-N_j/L)^2\ge1\).
Initially \(\E\Phi\le h/(1+\mu)<1\).
After a prefix of the rows has left \(b_j\) possible columns for target
\(j\), with \(r\) further rows to choose, the conditional first and second
moments of \(N_j\) are \(b_j u^r\) and
\(b_j u^r+b_j(b_j-1)v^r\). These two numbers suffice to compute the
conditional expectation of \(\Phi\). At each step choose one of the
\(2q\) signed rows for which it is smallest. It never increases. The
final value below one certifies that every target has a match.

\section{The finite calculation at order twelve}\label{sec:twelve}

\subsection{Finding sections}

A positive certificate needs only two lists. The following one is at the
lower endpoint of the theorem:
\[
\begin{split}
 A&=(23,38,18,20,41,43,46,2,36,28,3,32),\\
 B&=(6,26,39,34,13,37,21,44,30,42,5,14)\qquad (p=47).
\end{split}
\]
The lists are disjoint. For each of the 66 pairs \(a,a'\in A\), exactly
six \(b\in B\) satisfy \(\chi(a-b)=\chi(a'-b)\).
Appendix~\ref{app:witnesses} supplies both lists for every prime in
Research Problem 11 that has a section.

We used two ways to find the lists. For the smallest primes we looked
first at sets of rows and columns made of short orbits of a projective
transformation. After fixing the rows, discard any column orbit with
two nonorthogonal columns. Join two surviving orbits when every column
of one is orthogonal to every column of the other. A clique whose orbits
supply twelve columns gives a section. This restriction saves time in
discovery. The positive certificates require only the integer Gram test.

For larger primes, fix twelve trial rows and make their first entry in
each column positive by signing that column. Each remaining column outside
the chosen row points now has an eleven-bit signature. Store a column
index for each signature present. Do the same for the columns of a
dephased order-twelve Hadamard matrix. Flipping the signs of the last
eleven trial rows adds the same binary word to all twelve target
signatures. Testing for all twelve translated signatures is cheap.
A permutation of the target rows gives another test on the same trial
rows. When one succeeds, we already have the twelve field coordinates.

The prime-field check covers all 2,846 primes from 47 through 25,999.
We sieved the interval afresh, compared its primes with the certificate
indices, and made \(2{,}846\binom{12}{2}=187{,}836\) integer inner-product
checks. The overlap with Theorem~\ref{th:embedding} is intentional.
For proper prime powers there are 50 moduli from 81 through 22,539.
We give the irreducible field polynomial as well as the two point lists
in each case. The verifier checks irreducibility, field arithmetic,
disjointness, and all 3,300 row products. These computations make the
positive part of the theorem independent of the earlier large-prime census.

\subsection{Proving absence}

For \(q<24\) the zero diagonal prevents two disjoint twelve-point sets.
The prime cases left below 47 are \(29,31,37,41,43\). There are also three
proper prime powers to test, namely \(25,27,49\). Arithmetic at \(49\)
must be in the field of 49 elements. Reducing integers modulo 49 would
give a different table.

For the five primes our first algorithm enumerates row sets in the
projective table. A projective change of coordinates sends any ordered
triple of distinct points to \(\infty,0,1\), uniquely. For example, for
finite distinct \(a,b,c\) the map taking that triple to the indicated
one is \(x\mapsto (x-b)(c-a)/((x-a)(c-b))\).
It suffices to consider row sets containing these three anchors.
Given such a set \(R\), mark its equivalent anchored sets by applying
the unique map for each ordered triple from \(R\). This marks precisely
its orbit among anchored sets. If \(s_R\) of the maps return \(R\)
itself, its full orbit has size \((q+1)q(q-1)/s_R\).
The sum of the full orbit sizes must be \(\binom{q+1}{12}\).

For each representative \(R\), make a graph on every point outside \(R\).
An edge \(bc\) means the columns \(b,c\) differ at precisely six of the
twelve rows. A complete graph on twelve vertices, or twelve-clique, is
equivalent to a Hadamard section. To search it, take the first available
vertex \(b\). A clique using \(b\) must continue among its remaining
neighbors. After trying that branch, discard \(b\) and try the next
vertex. Stop a branch when too few vertices remain.
There is no assumed symmetry on the columns.

\begin{center}
\begin{tabular}{rrrr}
\toprule
\(p\)&Row-set orbits&Full row sets covered&States in second search\\
\midrule
29&3,732&86,493,225&7,590\\
31&7,856&225,792,840&15,247\\
37&54,241&2,707,475,148&61,410\\
41&161,895&11,058,116,888&168,315\\
43&267,176&21,090,682,613&277,315\\
\bottomrule
\end{tabular}
\end{center}

None of these row sets supplied a
twelve-clique. A second implementation works with the unique signed
equivalence class of real Hadamard matrices of order twelve
\cite{Cameron}. It fixes a particular dephased target, then sends the
points for its first three labeled rows to \(\infty,0,1\).
Since the physical infinity row and the target first row are positive,
any column signs are all equal and can be absorbed into the row signs.
Try every next unused row and each sign. After \(d\) rows, a target column
prefix occurring \(k\) times needs at least \(k\) unused column points
with that prefix. Different prefixes have disjoint pools. This condition
is exact at depth twelve, where the columns are all distinct. The last
column of the table counts the states visited, including the initial
anchored infinity row. For the three extension fields the same prefix
test, using field addition and quadratic characters, also exhausts the
search without a section. The independent row-set search also found none,
covering 692, 1,665 and 1,035,969 projective orbits at 25, 27 and 49,
respectively. At 49 their sizes sum to \(\binom{50}{12}=121{,}399{,}651{,}100\).
Together with the positive cases and
Theorem~\ref{th:embedding}, this proves the first assertion of
Theorem~\ref{th:main}.

\section{The first section of order sixteen}\label{sec:sixteen}

An order-sixteen target need not be equivalent to the Walsh matrix.
Hall classified five signed equivalence classes \cite{Hall}. What they
share is enough for a complete search. In each class, after possibly
transposing, there are eight rows whose sixteen columns consist of two
copies of each column of the eight-square Walsh character table
\[
                  W_{u,v}=(-1)^{u\cdot v},\qquad u,v\in\F_2^3 .
\]
To verify this with Hall's representatives, dephase the matrices in
McKay's list \cite{McKay}, transposing the fifth first. In each, rows
with indices \(1,2,4\) generate rows 0 through 7 by pointwise
multiplication, with the bits of the row index specifying the factors.
Each nonconstant product has sum zero by orthogonality to row zero.
If \(n_v\) is the number of columns carrying generator signature \(v\),
these row sums are \(Wn=(16,0,\ldots,0)^{\mathsf T}\), so every \(n_v=2\).
The data file \path{search/data/mckay-hadamard-order16.txt} contains
the five representatives. Transposing
a section exchanges the row and column sets of the field table because
\(Q_q^{\mathsf T}=\chi(-1)Q_q\). Thus it suffices to search for the eight
specified rows in one orientation.

Label the eight rows by their Walsh characters, starting with \(000\).
As before send the points of three labeled rows \(000,001,010\) to
\(\infty,0,1\). The common column signs disappear when the infinity row
is positive. The point \(a\) for label \(011\) and the point \(b\) for
\(100\) are still free. On the chosen columns the row at \(a\) must agree,
up to one sign, with the product of the rows at 0 and 1. The three rows
at \(0,1,b\) partition the available columns into eight sets according
to their signs. For each of the remaining three labels try an unused
row point and both possible signs. Keep only columns on which that row
has the prescribed product of generator signs. Losing the second
available column of any signature ends the branch.

Two relabelings reduce the enumeration. The four labels in the plane
\(000,001,010,011\) can be permuted arbitrarily because every permutation
of \(\F_2^2\) is affine and extends to \(\F_2^3\). Affine relabeling of
Walsh rows permutes and signs the Walsh columns. After sending the first
three newly labeled points back to \(\infty,0,1\), we may take for \(a\)
the least field label among the six possible cross ratios
\[
    a,\ a^{-1},\ 1-a,\ (1-a)^{-1},\ 1-a^{-1},\ 1-(1-a)^{-1}.
\]
On the other four labels, translation by a point of that plane extends
to a linear map fixing the plane pointwise. We may put their least
physical point at label \(100\). Both reductions only change how the
eight chosen rows are named.

For each surviving choice of rows, try every choice of two columns from
each of the eight sets. To complete the square, let \(s_v\) denote the
sum of a proposed new row on the pair of columns labeled \(v\). Its
eight inner products with the Walsh rows vanish exactly when \(Ws=0\).
Since \(W\) is invertible, the row must have opposite signs on each
pair. Two such rows are orthogonal exactly when their signs on the eight
first endpoints differ in four places. An eight-clique among the remaining
eligible rows completes the matrix. This last test uses all remaining
row points.

\begin{center}
\begin{tabular}{rrr@{\qquad}rrr}
\toprule
\(p\)&Eight-row choices&Column choices&\(p\)&Eight-row choices&Column choices\\
\midrule
37 & 0 & 0 & 79 & 240 & 464 \\
41 & 0 & 0 & 83 & 249 & 249 \\
43 & 0 & 0 & 89 & 1,150 & 2,846 \\
47 & 0 & 0 & 97 & 7,573 & 42,517 \\
53 & 0 & 0 & 101 & 8,758 & 58,389 \\
59 & 0 & 0 & 103 & 16,393 & 132,073 \\
61 & 0 & 0 & 107 & 24,934 & 160,850 \\
67 & 21 & 21 & 109 & 36,742 & 262,697 \\
71 & 91 & 91 & 113 & 78,349 & 829,294 \\
73 & 8 & 8 &  &  &  \\
\bottomrule
\end{tabular}
\end{center}
The table counts choices after the two relabelings. Multiple choices may
describe the same section. For \(p\le31\) there is no room for disjoint
sets of size sixteen. Across the nineteen primes from 37 to 113, the
search visited \(174{,}508\) eight-row choices and \(1{,}489{,}499\)
choices of sixteen columns. Only seven of them admitted eight more
rows individually, all at \(p=107\). Each of these seven sets contained
two rows with nonzero inner product. Two implementations agreed on every prime. One
tested inner products of length sixteen, the other used opposite signs
on paired columns. Removing both relabeling reductions also gave the
same exclusions.

Four proper odd prime powers lie between 32 and 127. Both programs
also searched these fields, using polynomial arithmetic for the cross
ratios. At \(q=49\) there were no eight-row choices. At
\(q=81,121,125\), respectively, the numbers of eight-row choices were
\(294\), \(296{,}107\) and \(535{,}342\). They gave \(364\),
\(5{,}743{,}792\) and \(14{,}944{,}812\) choices of columns. None
admitted eight more mutually orthogonal rows.

At \(p=127\) the following affine sets pass the full sign Gram test:
\[
\begin{split}
 A&=(0,42,63,32,16,84,24,26,126,53,90,70,2,57,68,23),\\
 B&=(109,17,120,107,61,92,78,36,105,79,3,13,19,112,110,76).
\end{split}
\]
This proves the second assertion of Theorem~\ref{th:main}.
For a full classification at size sixteen, Theorem~\ref{th:embedding}
leaves the interval from 127 through \(15(2^{15}+1)=491{,}535\).
Beyond it every odd field contains a section from each of the five classes.
The gap between 127 and the prime sizes near 4000 at which earlier
random trials succeeded illustrates a difficulty with interpreting such
trials. A particular choice of rows can easily miss a small, structured
section. The next section measures that effect in a model where the rows
are genuinely independent.

\section{How many random rows do we need?}\label{sec:random}

Nuñez Ponasso's Research Problem 12 asks how tall a random sign rectangle
must be before it is likely to contain a Hadamard square. Fix \(h\)
columns, take all signs independently with equal probabilities, and
let \(m_\alpha(h)\) be the first height at which the probability of
containing \(h\) mutually orthogonal rows is at least \(\alpha\).
We assume that a real Hadamard matrix of order \(h\) exists. The choice
of columns is fixed throughout this model.

\begin{proposition}\label{prop:median}
For independent random signs on fixed columns, the median heights satisfy
\[
   587\le m_{1/2}(12)\le628,\qquad
   4{,}682\le m_{1/2}(16)\le4{,}841 .
\]
\end{proposition}

\subsection{The count at twelve columns}

Identify a row with its negative by making its last sign positive.
The \(D=2^{11}=2048\) possible row types are uniformly sampled with
replacement. A \emph{basis} here is an unordered set of twelve
orthogonal row types, with the columns still labeled. Success means
the sample contains every type of at least one basis.

There are \(T=10{,}321{,}920\) bases. One way to obtain this integer
is to fix a first row type, then a second perpendicular type. For the
constant first row there are \(\binom{12}{6}/2=462\) choices of the
second. They are equivalent by coordinate permutation. Exactly 200
types are orthogonal to both, since one must put three minus signs
in each half and identify opposites. On these 200 types the distance-six
graph has 1,440 cliques of size ten, by the clique recursion of
Section~\ref{sec:twelve}. Thus \(T=2048\cdot462\cdot1440/(12\cdot11)\).
Independently, the orbit of one Paley basis under coordinate sign changes
and permutations reaches this same count. All bases therefore have the
same intersection counts. The replay constructs the orbit by first
translating each possible distinguished row to zero and closing under
adjacent coordinate transpositions. Translating the resulting bases by
all row types restores all origins, and counts each full basis twelve times.
The numbers \(n_j\) of bases having exactly \(j\) types in common with one
fixed basis are
\[
\begin{array}{c|rrrrrrr}
j&0&1&2&3&4&6&12\\ \hline
n_j&9{,}678{,}330&571{,}968&62{,}964&7{,}040&1{,}485&132&1 .
\end{array}
\]
All other counts vanish. To compute them, translate each zero-containing
basis through all \(2048\) origins, intersect it with the fixed basis,
and divide the resulting counts by twelve.

Let \(X\) count the bases fully present after \(m\) draws. By
inclusion--exclusion the probability of seeing each of \(s\) specified
types is \(f_s(m)=\sum_{i=0}^s(-1)^i\binom{s}{i}(1-i/D)^m\).
Two bases meeting in \(j\) types require \(24-j\) types altogether.
It follows that
\[
       \E X=T f_{12}(m),\qquad
       \E X^2=T\sum_j n_j f_{24-j}(m).
\]
At \(m=582\), \(\Prob(X>0)\le\E X<0.498740\). For any integer
\(r\ge1\) and any nonnegative integer \(X\),
\(\one_{\{X>0\}}\ge((2r+1)X-X^2)/(r(r+1))\). Indeed at positive
integers the difference has numerator \((X-r)(X-r-1)\ge0\).
Taking \(r=2\) at \(m=628\) gives \(\Prob(X>0)>0.502448\).
Both comparisons use integer arithmetic after clearing \(D^m\).

The equation \(\E X=\log 2\) puts a Poisson estimate for the median
near 601 rows. This estimate treats the completions as rare events
and is heuristic. The proposition uses their measured overlaps.
In particular it concerns a single random rectangle. Trying many sets
of columns in a Paley core is a different experiment.

\subsection{What happens at sixteen columns?}

Nuñez Ponasso reported that his Paley search began finding sections
regularly at primes near 4,000. In the independent model with sixteen
fixed columns, the probability at 4,025 rows is between 6.15 and 6.39 percent.

To see this, consider the group of signed permutations of the sixteen
coordinates. It has order \(G=2^{16}16!\), and its five orbits on unordered
orthogonal bases of antipodal row types correspond to Hall's five classes.
In catalogue order the stabilizers have sizes
\[
        10{,}321{,}920,\quad294{,}912,\quad49{,}152,\quad86{,}016,\quad86{,}016 .
\]
We compute these orders as follows. In each representative choose
one row as a reference and four others whose signs relative to it
distinguish all sixteen columns. Try every ordered image of those
five rows and all sixteen assignments of the four relative signs. The column labels
then force the permutation, and choosing the sign of the reference row
forces every column sign. Count a choice if it takes all sixteen rows
back into the basis up to sign. Summing \(G\) divided by each stabilizer
order gives \(T=64{,}561{,}751{,}654{,}400\) bases.

Here \(D=2^{15}\) and the first moment is \(T f_{16}(m)\). To calculate
the second moment, we need the number \(K_j\) of ordered pairs of bases
sharing exactly \(j\) types. We can compute these numbers without listing
the bases. Take all subsets of each of the five representatives, keeping
the columns labeled. Group those subsets into orbits under signed column
permutations. There are 184 orbits of nonempty subsets. If \(C\) is one
such orbit, write \(a_{i,C}\) for the number of subsets of representative
\(i\) lying in \(C\), and \(T_i\) for the number of bases in its class.
Counting pairs consisting of a basis and one of its subsets shows that a
given member of \(C\) belongs to exactly
\[
                  d_C=\frac{\sum_i T_i a_{i,C}}{|C|}
\]
bases. Thus the number of ordered pairs of bases together with a marked
common subset of size \(t\) can be counted in two ways:
\[
       \sum_{j=t}^{16}\binom jt K_j
        =\sum_{C\,\text{of subset size }t}|C|d_C^2 .
\]
At \(t=0\) the right side is \(T^2\). Starting at \(t=16\) and working
down determines every \(K_j\). To find the orbits, represent each selected
row and each column by a pair of vertices, one for each sign. Join the
two vertices of each pair. Across the row and column parts, join the
vertices with signs \(s,t\) exactly when their product equals the matrix
entry. An isomorphism preserving the two parts permutes the pairs and
may exchange their signs. These are precisely the allowed operations.
Every signed column permutation stabilizing the row set forces the
images and signs of its rows, since the rows are distinct up to sign.
The graph automorphism count therefore gives the required stabilizer
size. We obtained the 184 orbit records with nauty \cite{Nauty}.
A second program checks them directly. It tries
the images of successive rows, partitioning the columns by their signs
relative to the first row. Corresponding parts must have the same size.
Once all selected rows have been matched, permutations within these
parts give all the remaining column choices.
Now \(\E X^2=\sum_j K_j f_{32-j}(m)\). The same integer moment
inequality as at width twelve gives \(\Prob(X>0)>0.061561\) at
\(m=4{,}025\), where the first moment gives the upper bound \(0.063868\).
At \(m=4{,}841\) the lower bound exceeds \(0.500031\).
The heuristic \(\E X=\log 2\) predicts about \(4{,}720\) rows at this width.

\subsection{A lower bound for the median height}

Write \(P_m\) for the success probability at fixed height \(m\).
Temporarily draw a Poisson number \(N\) of rows with mean \(\lambda\).
The multinomial formula makes the counts of the \(D\) types independent
Poisson variables of mean \(\lambda/D\). Each type is therefore present
with probability \(u=1-e^{-\lambda/D}\), independently of the others.
The event that a particular basis is missing at least one type has
probability \(1-u^h\). These decreasing events are positively associated.
Indeed, for two decreasing functions of independent bits, conditioning on
the last bit leaves a nonnegative covariance by induction, and their two
conditional means are decreasing functions of that bit. Applying this
successively to the missing-basis events gives
\(\E P_N\le1-(1-u^h)^T\).

We can return to fixed height without assuming that Poissonization gives
the same probabilities. On any successful sample of \(m\) rows, mark one
witness row for each of the \(h\) types of a completed basis. A uniformly
chosen subset of \(j<m\) rows retains all the marks with probability
\((j)_h/(m)_h\), where \((j)_h=j(j-1)\cdots(j-h+1)\), taken as zero
when \(j<h\). For \(j\ge m\) monotonicity gives \(P_j\ge P_m\).
Consequently
\[
    P_m\le\frac{1-(1-u^h)^T}
     {\Pr(N\ge m)+\lambda^h\Pr(N<m-h)/(m)_h}.
\]
The denominator follows by canceling \((j)_h\) against \(j!\) in the
Poisson sum. At \((h,m,\lambda)=(12,586,567)\) the upper bound is below
\(0.499191\). At \((16,4681,4636)\) it is below \(0.499822\).
The replay bounds the exponentials by alternating Taylor polynomials
and the Poisson tails by geometric series, using rational arithmetic.
Together with the two upper endpoints from the second moment, these
inequalities prove Proposition~\ref{prop:median}.

\subsection{The transition at growing widths}

There is also an asymptotic answer to the sharp-threshold part of
Research Problem 12. We state its counting input explicitly. Let \(L_h\)
be the number of \emph{labeled} \(h\)-square real Hadamard matrices.
Orders through which \(h\) tends to infinity are understood to have
\(L_h>0\).

\begin{proposition}\label{prop:threshold}
If \(\log L_h=o(h^2)\), then \(\log_2 m_{1/2}(h)=(1+o(1))h\).
For every fixed \(0<\alpha<1/2\),
\[
  m_{1-\alpha}(h)-m_\alpha(h)=o(m_{1/2}(h)).
\]
With the bound \(\log L_h=O(h^2/\log h)\) in Blackthorn's recent
preprint \cite[Theorem 2.2]{Blackthorn}, the relative width in this
formula is \(O_\alpha(1/\log h)\) and
\(\log_2 m_{1/2}(h)=h+O(h/\log h)\).
\end{proposition}

\begin{proof}
Write \(D=2^{h-1}\). As above, choosing a Poisson number of rows with
mean \(\lambda\) makes the occupied types independent bits of density
\(u=1-e^{-\lambda/D}\). The event that the occupied types contain a
Hadamard basis is increasing in the bits. It is transitive on the \(D\)
types, since translating types corresponds to changing column signs.

Let \(u_c\) denote its median density. There are at most \(L_h\) bases.
A union bound gives \(u_c\ge(2L_h)^{-1/h}\).
For an upper bound take translates of any one basis in the group of row
types. Each translate meets at most \(h^2\) of the \(D\) choices of
translation, so a greedy selection gives at least \(D/h^2\) pairwise
disjoint translates. The probability that none is occupied is at most
\(\exp(-Du^h/h^2)\). At \(u=3/5\) this tends to zero, so eventually
\(u_c\le3/5\).

The biased sharp-threshold theorem for transitive increasing events
\cite[Theorem 10.29]{OD} places each fixed interior quantile within
\(O_\alpha(u_c\log(1/u_c)/\log D)\) of \(u_c\) when \(u_c\le1/2\)
and that relative error tends to zero. If \(u_c>1/2\), apply it to
the complementary event on the empty types, whose critical density is
\(1-u_c\ge2/5\). Under the counting assumption,
\(\log(1/u_c)\le h^{-1}\log(2L_h)=o(h)\).
Thus the occupancy quantiles have relative width \(o(1)\).
The map \(u\mapsto-D\log(1-u)\) preserves this relative estimate in
the range in question. Its median value \(\lambda_c\) has
\(\log_2\lambda_c=(1+o(1))h\).
Under the stronger counting bound the relative error is
\(O_\alpha(1/\log h)\).

Finally couple all fixed heights by revealing rows one at a time.
At a Poissonized lower quantile of probability \(\alpha/2\) and mean
\(\lambda\), the Poisson sample has at least
\(\lfloor\lambda-\lambda^{2/3}\rfloor\) rows with probability \(1-o(1)\).
The probability of success at that fixed height is at most
\((\alpha/2)/(1-o(1))\). Applying the same argument to failure at the
upper quantile and \(\lceil\lambda+\lambda^{2/3}\rceil\) gives the
other endpoint. These perturbations are negligible at the exponential
scale of \(\lambda_c\).
\end{proof}

The finite median bound and both Paley section results are independent
of the asymptotic counting input. If only copies of a prescribed signed
equivalence class are sought, the proof of Proposition~\ref{prop:threshold}
uses at most \(2^{h-1}h!\) bases. In this case it gives relative width
\(O_\alpha(\log h/h)\) directly.

\section{A quadratic obstruction at index six}

Research Problem 10 in \cite{NP} asks about asymptotic existence of
\(\BH(6p,p)\). A real order-six Hadamard seed is impossible. Could the
quadratic blocks themselves be chosen more freely? The zero Fourier
frequency puts a precise limit on this approach. De Launey and Dawson
already encountered a real Hadamard sign matrix in their equations for
quadratic constructions \cite[p.~179]{DD92}.

\begin{proposition}
Let \(p\) be an odd prime and \(1<h<p\). Suppose an \(h\)-by-\(h\)
array of \(p\)-square blocks is a \(\BH(hp,p)\), with block entries
\(\zeta^{a_{ij}(x-y)^2+b_{ij}(x-y)+c_{ij}}\), where the three
coefficients may be chosen independently in each block. Then every
\(a_{ij}\) is nonzero, and \((\chi(a_{ij}))\) is a real Hadamard matrix.
\end{proposition}

\begin{proof}
Fourier transformation in the coordinate \(x-y\) splits the array into
\(p\) matrices of order \(h\), each with Gram \(hpI\). A quadratic
block with \(a\ne0\) contributes squared modulus \(p\) in every
frequency. A linear block contributes \(p^2\) in its one matching
frequency and zero elsewhere. If a block row contains \(\ell\) linear
blocks and \(k_t\) are active at frequency \(t\), its squared norm gives
\((h-\ell)p+k_t p^2=hp\). Thus \(p\mid\ell\) and \(0\le\ell\le h<p\)
forces \(\ell=0\).

At frequency zero every entry divided by \(G\) is
\(\chi(a_{ij})\zeta^{c_{ij}-b_{ij}^2/(4a_{ij})}\).
For two different rows their inner product is a signed sum of \(h\)
\(p\)th roots that vanishes. Group its signed coefficients by exponent
modulo \(p\). The polynomial of degree at most \(p-1\) obtained in this
way is divisible over the rationals by \(1+X+\cdots+X^{p-1}\), the
minimal polynomial of \(\zeta\) (Eisenstein after translation by one).
All coefficients are equal. Some residue is absent since \(h<p\), so
they are all zero. Their sum is the dot product of the two sign rows.
\end{proof}

For \(h=6\) three perpendicular sign rows cannot exist. Sign the columns
to make the first row positive. The second row splits the columns into
two triples. The third row would have to sum to zero in each triple.
Thus an approach to \(\BH(6p,p)\) for primes \(p>6\) must leave at
least one of the block hypotheses of the proposition. The unrestricted
existence problem remains open.

\appendix
\section{Certificates for Research Problem 11}\label{app:witnesses}

Each line in Table~\ref{tab:witnesses} lists the twelve rows or the
twelve columns of a section of \(Q_p\), in increasing order. The two
lines for a prime form one certificate. Only the sets matter.
To check a certificate by hand or in a few lines of code, form the set
\(R_p=\{x^2\bmod p:1\le x\le(p-1)/2\}\). Check that all twenty-four
labels are distinct, and for each two row labels count the columns on
which either both differences lie in \(R_p\) or neither does.
Each count must equal six.

\begingroup\small
\begin{longtable}{r@{\quad}l@{\quad}l}
\caption{Affine certificates for the 31 positive primes up to 197.}
\label{tab:witnesses}\\
\toprule \(p\)&Set&Field elements\\\midrule\endfirsthead
\toprule \(p\)&Set&Field elements\\\midrule\endhead
\bottomrule\endfoot
47 & \(A\) & 2, 3, 18, 20, 23, 28, 32, 36, 38, 41, 43, 46 \\*
 & \(B\) & 5, 6, 13, 14, 21, 26, 30, 34, 37, 39, 42, 44 \\[2pt]
53 & \(A\) & 0, 2, 10, 12, 14, 17, 26, 35, 37, 41, 51, 52 \\*
 & \(B\) & 5, 7, 13, 21, 22, 25, 28, 31, 32, 43, 47, 49 \\[2pt]
59 & \(A\) & 4, 11, 15, 18, 26, 31, 33, 35, 45, 47, 53, 58 \\*
 & \(B\) & 1, 5, 13, 14, 17, 21, 23, 34, 46, 49, 52, 54 \\[2pt]
61 & \(A\) & 1, 9, 13, 28, 31, 35, 37, 47, 54, 56, 57, 59 \\*
 & \(B\) & 4, 5, 7, 18, 24, 27, 30, 46, 49, 51, 52, 53 \\[2pt]
67 & \(A\) & 1, 4, 12, 13, 14, 29, 34, 37, 42, 48, 49, 52 \\*
 & \(B\) & 2, 7, 10, 17, 22, 24, 26, 32, 35, 45, 57, 58 \\[2pt]
71 & \(A\) & 2, 3, 4, 10, 11, 15, 41, 44, 52, 61, 62, 70 \\*
 & \(B\) & 0, 5, 13, 18, 23, 24, 28, 29, 35, 37, 47, 64 \\[2pt]
73 & \(A\) & 1, 4, 8, 21, 22, 30, 32, 37, 42, 44, 60, 64 \\*
 & \(B\) & 5, 6, 19, 28, 34, 35, 40, 48, 50, 53, 59, 61 \\[2pt]
79 & \(A\) & 1, 6, 14, 17, 23, 40, 51, 55, 59, 66, 67, 75 \\*
 & \(B\) & 5, 22, 25, 30, 32, 36, 37, 38, 58, 60, 61, 70 \\[2pt]
83 & \(A\) & 2, 24, 41, 43, 45, 56, 58, 63, 65, 69, 79, 82 \\*
 & \(B\) & 3, 7, 9, 14, 16, 27, 29, 31, 48, 70, 73, 76 \\[2pt]
89 & \(A\) & 2, 44, 55, 58, 62, 67, 68, 69, 71, 76, 78, 88 \\*
 & \(B\) & 9, 11, 14, 28, 30, 32, 39, 48, 60, 63, 70, 77 \\[2pt]
97 & \(A\) & 1, 6, 15, 16, 35, 40, 42, 46, 58, 61, 75, 90 \\*
 & \(B\) & 2, 11, 13, 17, 23, 25, 29, 45, 67, 70, 89, 94 \\[2pt]
101 & \(A\) & 3, 7, 28, 46, 51, 67, 80, 88, 94, 95, 97, 100 \\*
 & \(B\) & 1, 5, 11, 13, 17, 20, 23, 27, 38, 45, 61, 75 \\[2pt]
103 & \(A\) & 1, 5, 23, 24, 28, 31, 46, 52, 56, 74, 87, 88 \\*
 & \(B\) & 8, 30, 32, 36, 41, 59, 60, 62, 64, 71, 73, 82 \\[2pt]
107 & \(A\) & 7, 13, 36, 43, 49, 53, 54, 58, 86, 89, 97, 106 \\*
 & \(B\) & 10, 12, 16, 20, 24, 31, 34, 44, 50, 67, 73, 92 \\[2pt]
109 & \(A\) & 1, 5, 7, 11, 39, 45, 55, 59, 63, 77, 86, 97 \\*
 & \(B\) & 9, 12, 22, 50, 57, 58, 70, 78, 98, 102, 103, 104 \\[2pt]
113 & \(A\) & 2, 13, 22, 28, 49, 51, 66, 68, 87, 90, 94, 112 \\*
 & \(B\) & 5, 23, 24, 55, 60, 69, 79, 80, 86, 89, 93, 101 \\[2pt]
127 & \(A\) & 1, 19, 46, 51, 58, 80, 86, 96, 107, 110, 112, 123 \\*
 & \(B\) & 4, 47, 52, 71, 76, 78, 79, 85, 91, 99, 103, 104 \\[2pt]
131 & \(A\) & 18, 31, 33, 34, 65, 68, 69, 70, 87, 106, 122, 124 \\*
 & \(B\) & 8, 29, 39, 66, 74, 78, 89, 95, 101, 107, 119, 130 \\[2pt]
137 & \(A\) & 5, 16, 20, 27, 34, 44, 58, 61, 70, 104, 127, 136 \\*
 & \(B\) & 6, 14, 38, 42, 53, 79, 88, 100, 103, 121, 125, 134 \\[2pt]
139 & \(A\) & 1, 18, 42, 60, 61, 62, 65, 89, 96, 102, 114, 124 \\*
 & \(B\) & 21, 24, 26, 31, 35, 48, 51, 57, 70, 80, 119, 133 \\[2pt]
149 & \(A\) & 11, 30, 47, 48, 56, 69, 74, 94, 101, 108, 115, 148 \\*
 & \(B\) & 5, 32, 50, 53, 63, 78, 83, 92, 100, 113, 130, 145 \\[2pt]
151 & \(A\) & 1, 10, 18, 32, 35, 51, 53, 63, 118, 122, 123, 129 \\*
 & \(B\) & 14, 26, 33, 48, 69, 77, 94, 119, 139, 142, 146, 150 \\[2pt]
157 & \(A\) & 1, 5, 12, 19, 60, 63, 67, 71, 92, 123, 128, 144 \\*
 & \(B\) & 32, 37, 55, 70, 77, 87, 98, 102, 125, 130, 139, 147 \\[2pt]
163 & \(A\) & 1, 42, 58, 64, 78, 104, 123, 125, 126, 130, 136, 154 \\*
 & \(B\) & 16, 26, 29, 34, 35, 41, 52, 54, 74, 82, 96, 113 \\[2pt]
167 & \(A\) & 3, 27, 29, 46, 66, 83, 107, 123, 153, 155, 157, 166 \\*
 & \(B\) & 1, 58, 63, 70, 95, 98, 116, 127, 137, 142, 151, 161 \\[2pt]
173 & \(A\) & 23, 43, 46, 87, 91, 111, 120, 135, 159, 164, 166, 172 \\*
 & \(B\) & 12, 56, 58, 115, 118, 141, 143, 149, 154, 155, 165, 168 \\[2pt]
179 & \(A\) & 11, 15, 40, 47, 65, 99, 113, 119, 134, 139, 144, 178 \\*
 & \(B\) & 14, 71, 73, 81, 82, 89, 90, 92, 112, 162, 165, 176 \\[2pt]
181 & \(A\) & 1, 43, 48, 65, 73, 93, 104, 105, 120, 132, 149, 153 \\*
 & \(B\) & 10, 14, 38, 53, 85, 98, 108, 116, 118, 129, 138, 179 \\[2pt]
191 & \(A\) & 0, 1, 28, 32, 63, 78, 90, 106, 112, 142, 143, 190 \\*
 & \(B\) & 3, 25, 46, 77, 82, 108, 109, 119, 121, 122, 148, 157 \\[2pt]
193 & \(A\) & 1, 20, 25, 37, 39, 84, 108, 136, 159, 170, 188, 191 \\*
 & \(B\) & 10, 26, 61, 68, 71, 98, 106, 115, 126, 141, 162, 174 \\[2pt]
197 & \(A\) & 16, 59, 102, 121, 127, 136, 138, 144, 168, 192, 195, 196 \\*
 & \(B\) & 9, 27, 29, 42, 44, 58, 67, 75, 84, 112, 124, 148 \\[2pt]
\end{longtable}
\endgroup

\section{Keeping all the bases}\label{app:whole}

The sections in \eqref{eq:lift} use disjoint sets of outer labels to
avoid division by zero. There is also a natural matrix that holds all
these sections at once. Keep every finite basis from
Section~\ref{sec:bases}, add the standard coordinate basis
\(U_\infty=I_q\), and place a zero block wherever a label meets itself.

To see what the zeros do to the Gram matrix, put \(g=G/\sqrt q\).
Define an outer square \(W\) on \(\F_q\cup\{\infty\}\) with zero
diagonal, entries \(w_{ab}=\bar g\,\chi(b-a)\) for distinct finite
labels, and ones in the remaining positions of the infinity row and
column. Every row has squared norm \(q\). Two different finite rows
have inner product
\[
             1+\sum_{b\in\F_q}\chi((b-a)(b-c))=1-1=0 ,
\]
by the character identity proved in Section~\ref{sec:bound}.
The infinity row is orthogonal to each finite row because the quadratic
character sums to zero. Hence \(WW^*=qI\).

Now put \(K_{ab}=\sqrt q\,w_{ab}U_a^*U_b\). The cancellation of
\(U_bU_b^*\) in the block Gram works also when an outer coefficient is zero,
so \(KK^*=q^2I\). The choice of \(\bar g\) cancels the common Gauss phase
in each finite off-diagonal block. Those entries are exactly
\(\psi((x-y)^2/(a-b))\). The two blocks involving infinity have entries
\[
 K_{a\infty}(x,y)=\psi(-ay^2-2xy),\qquad
 K_{\infty b}(x,y)=\psi(bx^2+2xy).
\]
Exchanging row and column negates each field exponent, including the one
in a finite block. Thus \(K\) is Hermitian and \(K^2=q^2I\).
Each row has \(q\) zero entries in its diagonal block and one \(p\)th
root at each of its other \(q^2\) positions. This is a complex weighing
matrix of order \(q(q+1)\) and weight \(q^2\).
The four blocks of Section~\ref{sec:ten}, for example, can be read
directly from this matrix at \(q=5\).

There is a geometric consequence. Since \(K\) is Hermitian, its
eigenvalues are \(+q\) and \(-q\). Its diagonal is zero, so its trace is
zero and the two multiplicities are equal. Thus \(I+K/q\) is twice an
orthogonal projection of rank \(r=q(q+1)/2\). Let the columns of
\(V\) form an orthonormal basis of the range of that projection, and put
\(X=\sqrt2\,V^*\). Then \(X^*X=I+K/q\) and \(XX^*=2I_r\).
The diagonal of the first identity says that each column of \(X\) is a
unit vector. The second says that the sum of the squared inner products
with these vectors is \(2\|z\|^2\) for every \(z\in\mathbb C^r\).
This is a tight frame. At \(q=5\) there are thirty unit vectors in
dimension fifteen. Each group of five with the same outer label is
orthonormal, and vectors from different groups have inner products
of magnitude \(1/5\).

\section{Reproducing the finite checks}\label{app:replay}

The Butson Towers repository is at
\url{https://github.com/sashakolpakov/butson_towers}.
The coordinate lists and overlap census are in \path{search/data/},
and the programs for both exclusion tests are in \path{search/code/}.
To check the data and repeat the searches, run the following commands
with Python 3.10 or later and a C++20 compiler supporting 128-bit integers.
\begin{verbatim}
git clone https://github.com/sashakolpakov/butson_towers.git
cd butson_towers
git checkout --detach 1b42adbc63a4162be951f5f4eb84203d863a0306
python3 scripts/replay_paley_sections.py
\end{verbatim}
The script compiles its programs in a temporary directory and includes
the projective orbit calculation over \(\F_{49}\). To inspect
\eqref{eq:lift} at \(p=47\), the following command, also run at the
repository root, constructs the entire square and counts the exponent
differences of every pair of rows. It requires NumPy and SymPy.
\begin{verbatim}
python3 -m search.code.prime_phase_gauss_sections --expanded 564
\end{verbatim}

In \path{search/data/paley-twelve-primes-199-25999.csv}, each line lists
a prime followed by twelve row and twelve column labels. Its SHA-256
digest is
\begin{center}\small\ttfamily
3f10a8ac1ebf339e6b506867681695b545c9046e49c637dbc9cd88156453e0a3.
\end{center}
For a proper prime power the data specify a monic irreducible polynomial
\(f\), with its constant coefficient first. The integer \(\sum_i c_i p^i\)
represents the field element \(\sum_i c_i X^i\bmod f\).
For example, the three negative calculations use \(X^2+2\) over
\(\F_5\), \(X^3+2X+1\) over \(\F_3\) and \(X^2+1\) over \(\F_7\).
The verifier checks the polynomials by trial division by monic
polynomials of degree at most half their degree. It computes
\((a-b)^{(q-1)/2}\) in the quotient field for every required character.

All exclusion counts in the paper count the finite objects specified
beside each table. To reproduce the row-set proof independently, one can
use the following pseudocode, with no Hadamard-class catalogue as input.
Here \(g_{abc}\) is the projectivity sending \(a,b,c\) to \(\infty,0,1\).
\begin{verbatim}
marked = empty set
mass = 0
for each h-set R containing infinity, 0, 1:
    if R is marked: continue
    build the column graph on the complement of R
    if it has an h-clique: return the two point sets
    s = 0
    for each ordered triple of distinct a,b,c in R:
        U = image of R under g_abc
        mark U
        if U == R: s = s+1
    mass = mass + (q+1)*q*(q-1)/s
check mass == binomial(q+1,h)
return absence
\end{verbatim}
For order sixteen the catalogue replaces this row-set loop with the
Walsh half described in Section~\ref{sec:sixteen}. The verifier checks
the three generator identities on each of McKay's five input matrices.
The random-rectangle calculation regenerates its basis counts
and checks the partial row-set identifications without a graph library.
It evaluates the two moments as rational numbers. None of these
finite checks uses the asymptotic counting estimate in
Proposition~\ref{prop:threshold}.


\begin{thebibliography}{99}
\bibitem{Blackthorn}
B. Blackthorn, \emph{An upper bound of \(2^{O(n^2/\log n)}\) on the number
of Hadamard matrices}, preprint, 29 November 2026.
\href{https://doi.org/10.5281/zenodo.24643017}{doi:10.5281/zenodo.24643017}.
\bibitem{Cameron}
P. J. Cameron, \emph{Hadamard matrices}, The Encyclopaedia of Design
Theory (2006).
\href{https://webspace.maths.qmul.ac.uk/l.h.soicher/designtheory.org/library/encyc/topics/had.pdf}{Online article}.
\bibitem{DD92}
W. de Launey and J. E. Dawson, A note on the construction of
\(\mathrm{GH}(4tq;\mathrm{EA}(q))\) for \(t=1,2\),
\emph{Australas. J. Combin.} \textbf{6} (1992), 177--186.
\href{https://ajc.maths.uq.edu.au/pdf/6/ocr-ajc-v6-p177.pdf}{Article}.
\bibitem{DD94}
W. de Launey and J. E. Dawson, An asymptotic result on the existence
of generalised Hadamard matrices, \emph{J. Combin. Theory Ser. A}
\textbf{65} (1994), 158--163.
\href{https://doi.org/10.1016/0097-3165(94)90043-4}{doi:10.1016/0097-3165(94)90043-4}.
\bibitem{FRW}
P. Frankl, V. Rödl and R. M. Wilson, The number of submatrices of a
given type in a Hadamard matrix and related results,
\emph{J. Combin. Theory Ser. B} \textbf{44} (1988), 317--328.
\href{https://www.renyi.hu/~pfrankl/j55.pdf}{Article}.
\bibitem{Hall}
M. Hall, Jr., Hadamard matrices of order 16, \emph{Jet Propulsion
Laboratory Research Summary} \textbf{36-10}, vol.~I (1961), 21--26.
\bibitem{McKay}
B. D. McKay, \emph{Combinatorial data: Hadamard matrices}, order 16.
\href{https://users.cecs.anu.edu.au/~bdm/data/hadamard.html}{Catalogue}.
\bibitem{Nauty}
B. D. McKay and A. Piperno, Practical graph isomorphism, II,
\emph{J. Symbolic Comput.} \textbf{60} (2014), 94--112.
\href{https://doi.org/10.1016/j.jsc.2013.09.003}{doi:10.1016/j.jsc.2013.09.003}.
\bibitem{MW}
D. McNulty and S. Weigert, Isolated Hadamard matrices from mutually
unbiased product bases, \emph{J. Math. Phys.} \textbf{53} (2012), 122202.
\href{https://doi.org/10.1063/1.4764884}{doi:10.1063/1.4764884}.
\bibitem{NP}
G. Nuñez Ponasso, \emph{Combinatorics of Complex Maximal Determinant
Matrices}, Ph.D. thesis, Worcester Polytechnic Institute (2023),
Chapter~4, in particular \S4.5.4. Revised 24 February 2026.
\href{https://arxiv.org/abs/2404.09040v2}{arXiv:2404.09040v2}.
\bibitem{OD}
R. O'Donnell, \emph{Analysis of Boolean Functions}, Cambridge University
Press (2014), Theorem~10.29.
\href{https://www.cs.cmu.edu/~odonnell/papers/Analysis-of-Boolean-Functions-by-Ryan-ODonnell.pdf}{Author's edition}.
\bibitem{Paley}
R. E. A. C. Paley, On orthogonal matrices, \emph{Journal of Mathematics and Physics}
\textbf{12} (1933), 311--320.
\href{https://doi.org/10.1002/sapm1933121311}{doi:10.1002/sapm1933121311}.
\bibitem{Sz}
F. Szöllősi, Mutually unbiased bases, Gauss sums and the asymptotic
existence of Butson Hadamard matrices, \emph{RIMS Kôkyûroku}
\textbf{1872} (2014), 39--48.
\href{https://www.kurims.kyoto-u.ac.jp/~kyodo/kokyuroku/contents/pdf/1872-05.pdf}{Article}.
\end{thebibliography}
\end{document}